\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{15334A}
\definecolor{lake}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=lake,linkcolor=lake,citecolor=lake,pdfauthor={Daniel Cahill},pdftitle={A nonconstant equality case for a common system over the field of 1021 elements}}
\newtheorem{thm}{Theorem}

\newcommand{\F}{\mathbb F}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\ai}{\par\medskip\noindent\textbf{Author and AI contributions.}
Daniel Cahill directed the research. OpenAI's ChatGPT developed the proofs, checked the arguments, drafted the manuscript and wrote the accompanying Lean proofs.}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\noindent{\color{lake}\small\textsc{Mathematics}\hfill 30 December 2026}\par
\vspace{2pt}\hrule\vspace{14pt}
{\raggedright\LARGE\bfseries\color{ink}A nonconstant equality case for a common system over the field of 1021 elements\par}
\medskip\noindent{\large Daniel Cahill}\par\medskip

\begin{abstract}
A complex phase on the nonzero squares of $\F_{1021}$ gives a nonconstant fractional colouring attaining the random density for Vajpeyi's second system. Every subgroup containing $5$ contains a square root of $5$. This answers Question 8.2 negatively in dimension one.
\end{abstract}
\section{The question}
For a prime $p$ and a function $f:\F_p^n\to[0,1]$, let $t_L(f)$ be the uniform average of $\prod_{j=1}^5 f(x_j)$ over all ordered solutions of $Lx=0$, including repeated coordinates. We use
\[
 L=L_2=\begin{pmatrix}1&1&-1&-1&0\\2&-2&3&0&-3\end{pmatrix}.
\]
For commonness and the Fourier projections see Vajpeyi \cite{V} and He \cite{He}. For $p\ge7$, Proposition 1.5 of \cite{V} gives a sufficient condition for nonconstant equality: a subgroup $J\le\F_p^\times$ containing $-1,3$ with $5\in J\setminus J^2$ and $2\notin J$, where $J^2=\{j^2:j\in J\}$. The question is whether such a subgroup must exist.
\begin{thm}
For $p=1021$ there is no such $J$, yet a nonconstant $f:\F_p\to[0,1]$ satisfies
\[
 t_L(f)+t_L(1-f)=1/16.
\]
\end{thm}
\section{A phase on the squares}
Trial division by the primes through $31$ gives respective remainders $1,1,1,6,9,7,1,14,9,6,29$, proving primality. The columns below are successive squares, starting at exponent one, reduced modulo $1021$.
\[
\begin{array}{c|rrrrrrrrr}
a\backslash k&0&1&2&3&4&5&6&7&8\\\hline
2&2&4&16&256&192&108&433&646&748\\
3&3&9&81&435&340&227&479&737&1018\\
5&5&25&625&603&133&332&977&915&5
\end{array}
\]
In particular $748^2\equiv-4$, so $2^{510}=-1$, $3^{255}=-1$ and $5^{255}=1$ in the field. If $5\in J$, then $5^{128}\in J$ and its square is $5$. This excludes every qualifying subgroup.

Let $H$ be the nonzero squares. The squaring map is two-to-one, hence $|H|=510$. Fermat's theorem and the degree bound identify $H$ with the roots of $X^{510}-1$. Thus $-1,3,5\in H$ and $2\notin H$. Identify $r^{255}$ on $H$ with its sign $\chi(r)\in\{1,-1\}$. This is multiplicative with $\chi(-1)=\chi(3)=-1$ and $\chi(5)=1$. Set
\[
 A_r=\begin{cases}1+i\chi(r)&r\in H,\\0&r\notin H,\end{cases}
 \quad h(x)=\sum_{r\in\F_p} A_r e_p(rx),\quad f(x)=\tfrac12+h(x)/2040,
\]
where $e_p(x)=\exp(2\pi i x/p)$ on integral representatives. Since $A_{-r}=\overline{A_r}$, $h$ is real. Orthogonality gives $\widehat h(r)=p^{-1}\sum_x h(x)e_p(-rx)=A_r$. Thus $h$ has zero mean and is nonconstant since $A_1=1+i$. Also $|h|\le510\sqrt2<1020$, proving the range claim.

\section{Exact cancellation}
The ten minors of the columns of $L$ in lexicographic order are
$-4,5,2,-3,1,-2,-3,3,3,3$. All are nonzero. Any three coordinates are therefore uniform and independent on a uniform solution, since the remaining pair is uniquely determined. Omitting one coordinate leaves a uniform solution of the equation obtained by eliminating it, as that coordinate is uniquely recovered. Up to nonzero scaling, the coefficients in the remaining order are
\[
\begin{array}{c|rrrr}
\text{omission}&\multicolumn{4}{c}{E_j}\\\hline
5&1&1&-1&-1\\
4&2&-2&3&-3\\
3&5&1&-3&-3\\
1&-4&5&2&-3\\
2&4&1&-2&-3
\end{array}
\]
Expanding the two products cancels all odd terms. The quadratic terms vanish by the mean and independence. Each fourth-order term has coefficient $2(1/2)=1$ apart from the scaling. Thus the deviation from $1/16$ is
\[
 2040^{-4}\sum_{j=1}^5\sum_{r\in\F_p}\prod_{\ell=1}^4 A_{E_{j,\ell}r}.
\]
Indeed each four-variable equation has $p^3$ solutions. Inserting its indicator $p^{-1}\sum_r e_p(-rE_j\cdot x)$ gives precisely the displayed normalization.

For omission five the product is $|A_r|^4=4$ on $H$, zero elsewhere. For omission three it vanishes off $H$. On $H$, $A_{5r}=A_{-3r}=A_r$, so it equals $(1\pm i)^4=-4$. For omissions four, one and two, a nonzero product would respectively require $2/3,2/5,-2\in H$, each impossible. The five sums in table order are therefore $2040,0,-2040,0,0$. This proves the theorem while leaving the sufficient condition intact.
\paragraph{Formal verification.}
The accompanying Lean proof checks primality and constructs the real-valued witness. It counts ordered solutions and expands both equation indicators together by character orthogonality. In dual coordinates $(a,b)$ the two surviving quartic contributions lie on $b=0$ and $a=3b$, respectively. This gives the same cancellation as the projected equations above. The final theorem includes the range, nonconstancy, normalized equality and obstruction for every subgroup.
\ai

\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}